\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx}

\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={A single-exponential size bound above the binary Plotkin point for odd forbidden list sizes},
  pdfauthor={Yiheng Fang}
}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}_2}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\Var}{\operatorname{Var}}

\title{A single-exponential size bound above the binary Plotkin point for odd forbidden list sizes}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
Above the Plotkin point for binary list decoding, the maximum
code size is bounded independently of block length. For each fixed odd
forbidden list size \(L\ge5\), we show that a code with at most \(L-1\)
words in every Hamming ball of relative radius \(\tau_L+\varepsilon\)
has size at most \(\exp(O_L(1/\varepsilon))\), replacing a Ramsey tower
by a single exponential. A quadratic bound on the expected
disagreement with the coordinatewise majority gives a
subcode refinement that increases the squared norm of the mean.
For \(L=5\), after polynomially many deletions we retain a fraction
of order \(1/\ln(1/\varepsilon)\) of the remaining words with
pair correlations below \(\beta+\beta^2/4\), where
\(\beta=1/(2\sqrt{1+\ln(1/\varepsilon)})\).
A sufficiently small linear upper bound in \(\varepsilon\) on pair
correlations gives a cubic size bound. For \(L=5\), polynomial bounds
also follow for codes of fixed density in affine spaces with a bounded
number of distinct negative correlation values below
\(-\varepsilon\). A projection \(P\) of logarithmic rank also gives
a polynomial bound if each residual pair correlation is at most
\(c(\varepsilon+\min\{\|Px\|^2,\|Py\|^2\})\) for a sufficiently
small absolute \(c\).
\end{abstract}

\vspace{4pt}

\section{Introduction}\label{sec:intro}

In worst-case list decoding, a received word determines a Hamming ball
of possible transmitted words. Bounding the number of codewords in
every such ball places a geometric constraint on the entire code.
The Plotkin point marks the transition from the existence of
positive-rate families to a bound on the size that is independent
of the block length. How this size bound grows as the decoding radius
approaches the transition from above is a basic extremal question in
the zero-rate regime.

We use \(L\) for the \emph{forbidden list size}, so a ball may contain
at most \(L-1\) codewords. For \(L=2k+1\), where \(k\ge2\), the binary
Plotkin point is
\[
 \tau_L=\frac12-2^{-2k-1}\binom{2k}{k}.
\]
For \(n\ge1\), a code \(C\subseteq\{-1,1\}^n\) is said to satisfy the
ball condition at excess \(\varepsilon>0\) if every ball of radius
\(\floor{(\tau_L+\varepsilon)n}\) centered in the sign cube contains
at most \(L-1\) words of \(C\). Write \(d_H\) for Hamming distance.
We use the normalized inner product
\(\ip{x}{y}=n^{-1}\sum_{j=1}^n x_jy_j\) and its induced norm.
Thus \(g(x,y)=\ip{x}{y}=1-2d_H(x,y)/n\) for sign words.
For nonempty \(C\), set \(\mu(C)=|C|^{-1}\sum_{x\in C}x\). All
logarithms denoted by \(\ln\) are natural.

Alon, Bukh and Polyanskiy \cite{ABP} gave a lower bound of order
\(1/\varepsilon\) for each fixed \(L\), a matching upper bound for
even \(L\), and the sharp order \(\varepsilon^{-3/2}\) for \(L=3\).
For fixed odd \(L\ge5\), their upper bound in Section~10 is a
Ramsey tower. The general list-recovery bound of Resch, Yuan and
Zhang \cite{RYZthreshold} also specializes to a hypergraph Ramsey
bound for binary list decoding. Their linear-in-\(1/\varepsilon\)
upper bound in \cite[Theorem~1]{RYZtight} applies to list decoding
over alphabets of size at least three. Alon \cite[Section~6]{Alon}
conjectured a polynomial size bound for fixed \(L\) in the binary case.

\begin{theorem}\label{thm:main}
Let \(L\ge5\) be odd, \(n\ge1\), and \(0<\varepsilon\le1/2\).
Suppose \(C\subseteq\{-1,1\}^n\) is nonempty and satisfies the ball
condition. With \(u=\varepsilon+\tau_L\norm{\mu(C)}^2\),
\(b_L=\tau_L/L^4\), and \(s_L=4L^2\), one has
\begin{equation}\label{eq:main}
 |C|<s_L^{\,2+\floor{(1+b_L)/(b_Lu)}}.
\end{equation}
In particular, \(|C|\le\exp(O_L(1/\varepsilon))\), uniformly in \(n\).
Define
\begin{equation}\label{eq:B}
 B_L=4L\bigl(L(L-1)^2/\tau_L+2^L\bigr).
\end{equation}
If every distinct pair satisfies \(g(x,y)\le\varepsilon/(2B_L)\), then
\begin{equation}\label{eq:cubic}
 |C|<\max\{4\textstyle\binom L2,\,8(B_L/\varepsilon)^3\}.
\end{equation}
\end{theorem}

The majority of \(L\) sampled codewords is an integral center.
We quantify how much the expected disagreement of an individual
sample with that center falls when the code has a nonzero mean.
Under the ball condition, a tuple of distinct samples has at least
one disagreement that exceeds this expectation by more than \(u\).
Revealing the words in order locates a conditional expectation
increment that is affine in the next word. Restricting to a subcode
with a larger squared mean makes the reciprocal of \(u\) decrease
by a fixed amount at each step. This gives \eqref{eq:main}. For
\eqref{eq:cubic} we instead bound the variance of the majority
disagreements by using the positive part of the third pair-correlation
moment.

For \(L=5\), the majority argument and the fractional radius
description of \cite{ABP} give complementary information.
Theorem~\ref{thm:expurgation} removes polynomially many words and
then retains a logarithmic fraction with pair correlations of
order \(1/\sqrt{\ln(1/\varepsilon)}\) from above.
Theorem~\ref{thm:affine} gives polynomial bounds for codes of fixed
density in an affine space with a bounded number of distinct
correlation values below \(-\varepsilon\). A variant tolerates
arbitrarily many values below a fixed negative threshold if the
ambient positive correlations are sufficiently small.
Theorem~\ref{thm:projected} gives polynomial bounds under a pointwise
residual correlation bound after projection of rank
\(O(\ln(1/\varepsilon))\). These two sufficient conditions
use, respectively, addition of directions in an affine space and
control of covariance within cells in a projected space.

\section{Majority disagreement and covariance}\label{sec:majority}

Let \(X^1,\ldots,X^L\) be independent uniform samples from a nonempty
subcode \(S\), with replacement. Write \(\mu=\mu(S)\),
\(t=\norm{\mu}^2\) and \(u_S=\varepsilon+\tau_Lt\).
For a sign column \(z\in\{-1,1\}^L\) let \(f_i(z)\) indicate that
row \(i\) disagrees with the majority, and let
\(D_i=n^{-1}\sum_j f_i(X^1_j,\ldots,X^L_j)\).
Then \(nD_i\) is an integer distance to the common majority center.

\subsection{The quadratic bias estimate and the size bound}\label{sec:bias}

For independent signs with plus probability \(p\), the expectation
of \(f_i\) is \(G(p)=L^{-1}\E h(U)\), where
\(U\sim\operatorname{Binomial}(L,p)\) and
\(h(a)=\min(a,L-a)\). Indeed, summing \(f_i\) over all rows counts
the minority signs, and the rows are exchangeable. For \(p=1/2\)
the other \(2k\) signs tie with probability
\(2^{-2k}\binom{2k}{k}\). A tie precludes disagreement, and a
strict majority among them produces disagreement with conditional
probability \(1/2\). Thus \(G(1/2)=\tau_L\), the fair-sign value
in \cite[Lemma~8]{ABP}.

Differentiating a Bernstein sum replaces its coefficient sequence
by its forward differences and multiplies by its degree. This follows
by using \(a\binom La=L\binom{L-1}{a-1}\) and
\((L-a)\binom La=L\binom{L-1}{a}\) on the two derivative terms
and shifting the first sum by one. The second forward difference of
\(h\) is \(-1\) at \(a=k-1,k\) and zero elsewhere. Applying the
differentiation rule twice to \(G\) gives
\[
 G''(p)=-2k\binom{2k-1}{k-1}[p(1-p)]^{k-1}.
\]
Set \(F(v)=\tau_L-G((1+v)/2)\) and
\(c_k=2k\binom{2k-1}{k-1}4^{-k}\). The function \(F\) is even,
\(F(0)=F'(0)=0\), and \(F''(v)=c_k(1-v^2)^{k-1}\).
For \(0<v\le1\), integration twice gives
\[
 \frac{F(v)}{v^2}
 =c_k\int_0^1 (1-z)(1-v^2z^2)^{k-1}\,dz
 \ \ge\ F(1)=\tau_L.
\]
Evenness extends the inequality to negative \(v\).
At coordinate \(j\), use \(v=\mu_j\), then average to obtain
\begin{equation}\label{eq:bias}
 \E D_i\le\tau_L(1-\norm{\mu}^2).
\end{equation}

Assume \(m=|S|\ge s_L\) and \(S\) satisfies the ball condition.
Let \(F_{i,r}=\E[D_i\mid X^1,\ldots,X^r]\) for \(0\le r\le L\).
For every tuple with distinct words some \(D_i>\tau_L+\varepsilon\).
By \eqref{eq:bias} the sum of its \(L\) increments exceeds \(u_S\),
so at least one increment exceeds \(u_S/L\). A union bound on
collisions gives \(\Pr(\text{some repeat})\le\binom L2/m<1/2\).
Among the \(L^2\) increment events one has probability at least
\(1/(2L^2)\). Fix \(i,r\) and a prefix of length \(r-1\)
on which that event has conditional probability at least \(1/(2L^2)\).

With this prefix fixed, let \(H_j(z)\) be the expected value of
\(f_i\) in column \(j\) when the sign of row \(r\) is fixed to \(z\)
and the future rows are averaged. Then \(F_{i,r}-F_{i,r-1}\),
as a function of \(X^r=x\), is \(\ip{a}{x-\mu}\) with
\(a_j=(H_j(1)-H_j(-1))/2\). Since \(0\le H_j\le1\),
\(\norm{a}\le1/2\). Choose \(S_1\) to consist of exactly
\(\floor{m/(2L^2)}\) witnesses to the increment event and put
\(S_2=S\setminus S_1\). If \(q=|S_1|/m\), then
\(1/s_L\le q\le1/2\) and \(\norm{\mu(S_1)-\mu}>2u_S/L\)
by averaging the increment and applying Cauchy--Schwarz. Expansion
of squared norms gives
\begin{align}
 q\norm{\mu(S_1)}^2+(1-q)\norm{\mu(S_2)}^2-\norm{\mu}^2
 &=q\norm{\mu(S_1)-\mu}^2+(1-q)\norm{\mu(S_2)-\mu}^2
 \notag\\
 &>u_S^2/L^4. \label{eq:split}
\end{align}
There is a part \(S'\) with at least \(m/s_L\) words and
\(u_{S'}\ge u_S+b_Lu_S^2\). Since \(0<u_S\le1\), this implies
\begin{equation}\label{eq:reciprocal}
 \frac1{u_S}-\frac1{u_{S'}}\ \ge\
 \frac{b_L}{1+b_Lu_S}\ \ge\ \frac{b_L}{1+b_L}.
\end{equation}
Set \(N=1+\floor{(1+b_L)/(b_Lu_C)}\). Starting from
\(|C|\ge s_L^{N+1}\) allows \(N\) steps, since before step \(j+1\)
the size is at least \(s_L^{N+1-j}\). The total decrease in
\eqref{eq:reciprocal} would exceed \(1/u_C\). This contradiction
proves \eqref{eq:main}.

\subsection{A covariance criterion}\label{sec:cov}

For a uniform word \(X\) in \(S\), let
\(K_{jh}=\E[(X_j-\mu_j)(X_h-\mu_h)]\) and
\(\sigma^2=n^{-2}\sum_{j,h}K_{jh}^2\).

\begin{lemma}\label{lem:cov}
If \(|S|\ge4\binom L2\) and \(\sigma\le u_S/B_L\), then some
\(L\) distinct words of \(S\) have distance at most
\(\floor{(\tau_L+\varepsilon)n}\) from their coordinatewise majority.
\end{lemma}

\begin{proof}
The polynomial
\[
 P_i(y)=\sum_{z\in\{-1,1\}^L} f_i(z)
                 \prod_{r=1}^L\frac{1+y_rz_r}{2}
\]
is affine in each variable separately and agrees with \(f_i\) at sign
inputs. For \(A\subseteq[L]=\{1,\ldots,L\}\), let \(a_{i,A}(v)\)
be the mixed derivative of \(P_i\) in the variables indexed by \(A\)
at \((v,\ldots,v)\), with \(A=\varnothing\) denoting evaluation.
For nonempty \(A\), \(|a_{i,A}(v)|\le1\) for \(|v|\le1\):
after differentiation, the terms in the \(A\)-signs have absolute
coefficients \(2^{-|A|}\), and the remaining signs are averaged
with probability weights. The identity \(P_i(-y)=P_i(y)\)
gives \(a_{i,\{r\}}(0)=0\). Its derivative along the diagonal is
a sum of \(L-1\) mixed derivatives, so
\(|a_{i,\{r\}}(v)|\le (L-1)|v|\).

Expand in each column at \((\mu_j,\ldots,\mu_j)\).
The resulting summands of \(D_i\) are
\[
 V_{i,A}=\frac1n\sum_j a_{i,A}(\mu_j)\prod_{r\in A}(X^r_j-\mu_j).
\]
The empty-set summand is constant. Nonempty summands have mean
zero, and two distinct nonempty summands have covariance zero
because a word index in their symmetric difference gives an
independent mean-zero factor. For nonempty \(A\),
\[
 \E V_{i,A}^2=n^{-2}\sum_{j,h}
           a_{i,A}(\mu_j)a_{i,A}(\mu_h)K_{jh}^{|A|}.
\]
Since \(|K_{jh}|\le1\), this is at most \(\sigma^2\) for
\(|A|\ge2\). For a singleton, Cauchy--Schwarz bounds it by
\(\sigma n^{-1}\sum_j a_{i,A}(\mu_j)^2\le \sigma(L-1)^2t\).
It follows that
\begin{equation}\label{eq:variance}
 \Var(D_i)\le L(L-1)^2t\sigma+2^L\sigma^2 .
\end{equation}
By \eqref{eq:bias}, Chebyshev's inequality bounds
\(\Pr(D_i>\tau_L+\varepsilon)\) by \(\Var(D_i)/u_S^2\).
Use \(t\le u_S/\tau_L\), \(\sigma\le u_S/B_L\),
and \(B_L\ge1\) to see that this probability is at most \(1/(4L)\).
The union of the \(L\) failures has probability at most \(1/4\).
The probability that a word is repeated is also at most \(1/4\).
Thus a distinct tuple meets all \(L\) distance bounds, with the
floor following by integrality.
\end{proof}

For use here and in Section~\ref{sec:projection}, consider any
random vector \(Z\) of finite support in a real inner product space,
with independent copy \(Z'\), and covariance \(\Sigma_Z\).
For vectors \(v,w\), let \(v\otimes w\) denote the operator
\(z\mapsto v\ip{w}{z}\). The Frobenius norm \(\|\cdot\|_{\mathrm F}\)
uses any orthonormal basis. For \(T=\ip{Z}{Z'}\), independence
and expansion in that basis give
\[
 \E T^2=\|\E[Z\otimes Z]\|_{\mathrm F}^2
       \ge\|\Sigma_Z\|_{\mathrm F}^2,\qquad
 \E T^3=\sum_{a,b,d}(\E[Z_aZ_bZ_d])^2\ge0 .
\]
The first inequality uses
\(\E[Z\otimes Z]=\Sigma_Z+(\E Z)\otimes(\E Z)\), whose cross
term is nonnegative by positivity of \(\Sigma_Z\).
Thus, with \(T_+=\max(T,0)\),
\begin{equation}\label{eq:moment}
 \|\Sigma_Z\|_{\mathrm F}^3
 \le(\E T^2)^{3/2}\le\E|T|^3\le2\E T_+^3 .
\end{equation}
For \(Z=X\), the covariance has entries \(K_{jh}/n\) in the
normalized orthonormal basis, so its Frobenius norm is \(\sigma\).
Under the pair hypothesis of Theorem~\ref{thm:main}, the positive
cubic moment is at most \((\varepsilon/(2B_L))^3+1/|C|\), with the
second term accounting for equal sampled words. If
\(|C|\ge\max\{4\binom L2,8(B_L/\varepsilon)^3\}\), then
\(2\E T_+^3\le\tfrac12(\varepsilon/B_L)^3\le(u_C/B_L)^3\).
Lemma~\ref{lem:cov} contradicts the ball condition and completes
the proof of Theorem~\ref{thm:main}.

\section{Five-word radius and expurgation}\label{sec:expurgation}

For five sign words \(x^1,\ldots,x^5\) let
\[
 R=\min_{y\in[-1,1]^n}\max_{1\le i\le5}
            \frac1{2n}\sum_{j=1}^n(1-x^i_jy_j)
\]
be their fractional relative radius. Put \(\tau=\tau_5=5/16\) and
\[
 g_{ab}=g(x^a,x^b),\qquad
 q_i=\frac1n\sum_j\prod_{\ell\ne i}x^\ell_j,\qquad
 h_i=\sum_{\substack{a<b\\a,b\ne i}}g_{ab}-q_i,\qquad
 H=\sum_{i=1}^5h_i.
\]

\begin{lemma}\label{lem:dual}
The fractional radius \(R\) is the maximum of
\begin{equation}\label{eq:dual}
 \frac{1-g_{ab}}4\quad(a<b),\qquad
 \tau-\frac{h_i}{16},\qquad
 \tau-\frac{H-2h_i}{48}\quad(1\le i\le5).
\end{equation}
There is an integral center at Hamming distance at most \(nR+5/2\)
from each word.
\end{lemma}

\begin{proof}
The weighted-radius duality of Alon, Bukh and Polyanskiy
\cite[Lemmas~5--6]{ABP} follows by applying the minimax theorem to
the fractional-center cube and the simplex of probability weights
\(w=(w_1,\ldots,w_5)\). For a fixed \(w\), minimizing the weighted
distance acts coordinatewise. A sign column \(z\) contributes
\[
 m_w(z)=\min\left(\sum_{i:z_i=1} w_i,\ \sum_{i:z_i=-1}w_i\right).
\]
Thus \(R\) is the maximum of \(n^{-1}\sum_j m_w(z^j)\) over
the simplex. The objective is affine on each cell cut out by the
equations \(\sum_{i\in I}w_i=1/2\). Complementation reduces the
equations to singletons and pairs.

For completeness, the following classifies the candidates in
the five-word companion table of \cite{ABP}.\footnote{The authors'
weight table is available at \url{https://www.borisbukh.org/code/listdecoding17.html}.}
On a face, discard the zero coordinates and let \(m\) be the
support size. For \(m=1\) we have a simplex vertex, and for \(m=2\)
the only additional candidate has weights \(1/2,1/2\).
When \(m\ge3\), a tight singleton leaves no independent tight
equation: no pair of other positive coordinates can sum to \(1/2\)
except the complementary pair when \(m=3\).
With no tight singleton, put an edge between positive coordinates
whose weights sum to \(1/2\). In a connected component with an odd
cycle all weights are \(1/4\). A bipartite component, including an
isolated vertex, has one free parameter, with weights \(a\) and
\(1/2-a\) on its two classes. For a vertex of a cell the tight
equations together with the sum constraint must determine all
weights, since otherwise a small perturbation in either direction
preserves the cell.
For \(m=3\), a pair equation is equivalent to a singleton equation
on that face, so no vertex has support three. For \(m=4\), a
triangle forces the fourth weight to be \(1/4\).
If the graph is bipartite it must be connected to yield a vertex.
A \(2+2\) bipartition leaves the sum unchanged as the free parameter
varies, whereas a \(1+3\) bipartition gives all weights \(1/4\).
For \(m=5\) an odd-cycle component has at most three vertices,
as four weights of \(1/4\) leave no mass for the fifth. A triangle
then leaves two isolated vertices with total weight \(1/4\), so
the weights are undetermined. If the graph is bipartite and
connected, the \(2+3\) partition would force zeros, whereas the
\(1+4\) partition gives \(1/3\) on its singleton and \(1/6\)
elsewhere. This leaves precisely the three nonzero cost types
in the published table.

The half-pair cost is \((1-z_a z_b)/4\). For the other two types,
fix the distinguished index \(i\) and reverse all signs if
necessary so that \(z_i=1\). Write \(d\) for the number of plus
signs among the other four. The column contribution \(h_i(z)\)
equals
\(\binom d2+\binom{4-d}2-d(4-d)-(-1)^{4-d}\).
In the sum \(H(z)\), exactly \(d\) other omissions have \(d\)
plus signs in their four positions, and \(4-d\) omissions have
\(d+1\) plus signs. This gives Table~\ref{tab:column-costs}.
\begin{table}[!htbp]
\caption{Column forms and scaled dual costs by number of plus signs
among the four positions other than \(i\), with \(z_i=1\).}
\label{tab:column-costs}
\centering
\begin{tabular}{@{}lrrrrr@{}}
\toprule
\(d\) & \(0\) & \(1\) & \(2\) & \(3\) & \(4\)\\
\midrule
\(h_i(z)\) & \(5\) & \(1\) & \(-3\) & \(1\) & \(5\)\\
\(H(z)-2h_i(z)\) & \(-1\) & \(-9\) & \(-1\) & \(7\) & \(15\)\\
\(16m_w(z)\), uniform on the other four & \(0\) & \(4\) & \(8\) & \(4\) & \(0\)\\
\(48m_w(z)\), weight \(1/3\) at \(i\) & \(16\) & \(24\) & \(16\) & \(8\) & \(0\)\\
\bottomrule
\end{tabular}
\end{table}
The cost on a simplex vertex is zero. The displayed values and
column averaging give \eqref{eq:dual}.

For the rounding claim, as in \cite[Proposition~4]{ABP},
take a vertex of the polytope of centers attaining distances
at most \(nR\). If more than five coordinates were strictly
between \(-1\) and \(1\), a nonzero perturbation supported there
could preserve all five distance functionals in both directions.
Rounding the at most five interior coordinates to their nearest
endpoints changes each unnormalized distance by at most \(1/2\)
per coordinate.
\end{proof}

The dual costs can also be reproduced in rational arithmetic.
For each of the \(\binom{20}{4}=4845\) choices of four active
equations from the five zero, five singleton and ten pair
equations, adjoin \(\sum_iw_i=1\) and keep the unique solution
if it exists and is nonnegative. This gives 25 distinct vertices,
including the five zero-cost vertices. Evaluating the 32 sign
columns at all 25 vertices checks all 800 vertex--column identities.

\begin{theorem}\label{thm:expurgation}
There are absolute constants \(A,B>0\) with the following property.
Let \(n\ge1\), \(0<\varepsilon\le1/64\), and let \(C\) satisfy
the ball condition for \(L=5\). Set
\(\beta=1/(2\sqrt{1+\ln(1/\varepsilon)})\).
Either \(|C|\le A\varepsilon^{-B}\), or \(C\) has a subcode \(C'\)
with
\begin{equation}\label{eq:retention}
 |C'|\ge\frac{|C|-A\varepsilon^{-B}}{7(1+\ln(1/\varepsilon))}
\end{equation}
such that for all distinct \(x,y\in C'\),
\begin{equation}\label{eq:expurgated-pairs}
 \begin{aligned}
 d_H(x,y)&>(1/4+2\varepsilon)(n-8),\\
 g(x,y)&<\beta+\beta^2/4 .
 \end{aligned}
\end{equation}
\end{theorem}

\subsection{Packing correlated paths}\label{sec:paths}

Suppose every quintuple of distinct words in a sign code has
\(R>\tau+\eta\), with \(0<\eta\le1/64\).
For \(0<\beta,\gamma\le1/2\), consider a family of disjoint
ordered triples \((A,B_1,B_2)\) of distinct words with
\begin{equation}\label{eq:path-fractional}
 g(A,B_1),g(A,B_2)\ge\beta,\qquad g(B_1,B_2)\ge-16\eta+\gamma .
\end{equation}
Here disjointness means that no word occurs in two triples. Set
\begin{equation}\label{eq:path-count}
 v=\frac{\beta}{32},\qquad
 K=100^{\,2+\floor{(1+b_5)/(b_5\tau v^2)}},\qquad
 J_{\rm path}=\max\{K,\ceil{768/\gamma}\}\,\frac{768}{\gamma}.
\end{equation}
We show that the family has fewer than \(J_{\rm path}\) triples.

Let the family have \(m\ge\max\{K,\ceil{768/\gamma}\}\) triples,
the smaller case being immediate. Each leaf position defines a code
of \(m\) distinct words with the integral ball condition at \(\eta\),
since an integral center is a fractional center. By \eqref{eq:main},
the leaf means \(\mu_1,\mu_2\) have norms less than \(v\).

Draw three independent uniform triple indices with replacement.
Take \(x^1,x^2,x^3\) to be the apex and two leaves from the first
index, and \(x^4,x^5\) to be one leaf from each of the other
two indices, independently choosing between the two leaf positions
with probability \(1/2\). Write \(\mu=(\mu_1+\mu_2)/2\),
\(p=\E(B_1B_2)\) with entrywise multiplication, and
\(t=\|\mu\|^2\). The six pair terms and the quartic in \(h_1\) have
expectations given by independence of the indices, so
\begin{align}
 \E h_1&=\E g(B_1,B_2)+2\ip{\mu_1+\mu_2}{\mu}
            +t-\ip{p}{\mu^2}\notag\\
       &\ge-16\eta+\gamma+4t,\label{eq:pooled}
\end{align}
since \(|p_j|\le1\). The column values in the proof of
Lemma~\ref{lem:dual} give \(h_1+16\eta\le6\). This variable
is negative on the failure event \(h_1<-16\eta\), so
\(\Pr(h_1\ge-16\eta)\ge\gamma/6\).
The collision probability for the indices is at most
\(3/m\le\gamma/12\). Accordingly, we can fix the first triple
and both leaf positions for the last two indices so that
\(h_1\ge-16\eta\) with distinct indices with conditional probability
at least \(\gamma/12\).

Now only the last two indices are random. By \eqref{eq:dual},
\(R\le\tau+\eta\) is equivalent to the inequalities
\(g_{ab}\ge-1/4-4\eta\), \(h_i\ge-16\eta\), and
\(H-2h_i\ge-48\eta\). The three fixed pairs pass by
\eqref{eq:path-fractional} and \(12\eta\le1/4\).
Each expected pair with one random leaf has absolute value at
most \(v\), and \(|\E g_{45}|\le v^2\).
The expected quartic has absolute value at most \(v^2\) for
\(i\le3\) and at most \(v\) for \(i=4,5\), by independence
and Cauchy--Schwarz. Table~\ref{tab:path-slack} lists the other sixteen forms \(F\),
their thresholds \(\theta_F\), and bounds \(c_F\) on the absolute
affine coefficient of either random leaf sign in one column.
\begin{table}[!htbp]
\caption{Expected slack and single-leaf affine coefficient bounds
after the first triple and both remaining leaf positions are fixed.}
\label{tab:path-slack}
\centering
\begin{tabular}{@{}lccc@{}}
\toprule
\(F\) & Lower bound on \(\E F\) & \(\theta_F\) & \(c_F\)\\
\midrule
Seven pairs with random leaves & \(-v\) & \(-1/4-4\eta\) & \(1\)\\
\(h_2,h_3\) & \(\beta-5v-v^2\) & \(-16\eta\) & \(2\)\\
\(h_4,h_5\) & \(2\beta-16\eta+\gamma-4v\) & \(-16\eta\) & \(2\)\\
All five \(H-2h_i\) & \(2\beta-48\eta-23v\) & \(-48\eta\) & \(8\)\\
\bottomrule
\end{tabular}
\end{table}
For \(h_2,h_3\) the pair part contains one fixed spoke, and
for \(h_4,h_5\) it contains the three fixed pairs.
In \(H-2h_i\), a pair through \(i\) has coefficient three and
any other pair has coefficient one. The fixed spokes contribute
at least \(2\beta\), the fixed leaf pair at least \(-48\eta\),
and the other pairs have total coefficient at most 18, since
the sum of all pair coefficients is 18. The quartic coefficients
are \(+1\) for \(q_i\) and \(-1\) for the other four, with total
expected cost at most \(3v^2+2v\le5v\).
For the coefficient bounds, changing a single sign changes the
weighted cost \(m_w\) by at most its weight.
The affine coefficient is half the change. Scaling by 16
or 48 in \eqref{eq:dual}, and using maximum weights \(1/4\)
and \(1/3\), respectively, gives the stated bounds for the last
three rows. Pair monomials have coefficient at most one.
In each row, \(v=\beta/32\) and \(\beta\le1/2\) imply
\((\E F-\theta_F)/c_F\ge\beta/8\).

On the event of probability at least \(\gamma/12\) just obtained,
\(h_1\) passes and the five words are distinct. Hence one of the
sixteen forms fails. Some fixed \(F\) has
\((F-\E F)/c_F<-\beta/8\) with probability at least
\(\gamma/192\). Reveal the two remaining indices in order.
The sum of the two conditional expectation increments of \(F/c_F\)
is \((F-\E F)/c_F\). One increment is below \(-\beta/16\)
with probability at least \(\gamma/384\), and we can fix any preceding
draw to preserve this lower probability bound. As a function of the
next leaf \(W\), the increment is \(\ip{a}{W-\mu_W}\),
where \(\mu_W\) is the mean at its selected leaf position.
The normalized column coefficients have absolute value at most one
after averaging future draws, so \(\|a\|\le1\).

Select exactly \(\floor{\gamma m/384}\) indices realizing the
decrement. They constitute a fraction at least \(\gamma/768\)
of the family. Their mean at the selected leaf position differs
from \(\mu_W\) by norm greater than \(\beta/16=2v\).
Since \(\|\mu_W\|<v\), the selected mean has norm greater than
\(v\). By \eqref{eq:main} this leaf subcode has fewer than \(K\)
words. Thus \(m<768K/\gamma\), which proves the asserted packing
bound \eqref{eq:path-count}.

\subsection{Shortening and extracting a subcode}\label{sec:shortpaths}

For \(n\ge9\), now use the integral ball condition at
\(\varepsilon\). We claim that deleting at most
\(\max\{2^{55},3\cdot2^{40}J_{\rm path}\}\) words destroys every
ordered triple of distinct words satisfying
\begin{equation}\label{eq:path-integral}
 \begin{aligned}
 d_H(A,B_1),d_H(A,B_2)&\le(1-\beta)(n-8)/2,\\
 d_H(B_1,B_2)&\le(1+16\varepsilon-\gamma)(n-8)/2 .
 \end{aligned}
\end{equation}
For \(n<56\) we can delete the whole code. For \(n\ge56\),
take a maximal family of \(m\) disjoint triples satisfying
\eqref{eq:path-integral}. Their original correlations satisfy
\eqref{eq:path-fractional} with \(\eta=\varepsilon\), as both
multipliers of \(n-8\) are nonnegative. For each triple the fraction of
unanimous coordinates is
\((1+g(A,B_1)+g(A,B_2)+g(B_1,B_2))/4\ge3/16\).
This identity follows by evaluating the indicator of unanimity
on three signs. Sampling eight coordinates without replacement,
each successive draw is unanimous with conditional probability
at least \(1/16\) after previous successes, since
\(3n/16-7\ge n/16\). Thus some eight coordinates are unanimous
on at least \(m16^{-8}\) triples. Of these, at least \(m2^{-40}\)
share a fixed sign pattern there.

Keep all codewords with that pattern and shorten on the eight
coordinates. The map is injective, preserves distances, and converts
the surviving triples to \eqref{eq:path-fractional} on length \(n-8\).
Every shortened quintuple has \(R>\tau+\varepsilon\). Otherwise
Lemma~\ref{lem:dual} would give an integral center with distance
at most \((\tau+\varepsilon)(n-8)+5/2\le(\tau+\varepsilon)n\)
after restoring the pattern, violating the original ball condition
because the distances are integers. If \(m>0\), the packing bound
implies \(m<2^{40}J_{\rm path}\). Removing the words of the
maximal family destroys all triples, proving the claim also when \(m=0\).

To prove Theorem~\ref{thm:expurgation}, take its value of \(\beta\)
and put \(\gamma=\min\{\beta,8\varepsilon\}\).
If \(n<32/\beta^2\), then
\[
 |C|\le 2^n<2^{128}\varepsilon^{-128\ln2}.
\]
For \(n\ge32/\beta^2\) use the deletion claim. Its budget is
bounded by an absolute power of \(1/\varepsilon\) times an
absolute constant, because \(\beta^{-2}=4(1+\ln(1/\varepsilon))\)
and \(\gamma^{-1}=\max\{\beta^{-1},(8\varepsilon)^{-1}\}\).

Join two surviving words if
\(d_H(x,y)\le(1-\beta)(n-8)/2\). Neighbors of a vertex
have correlation at least \(\beta\) with it. Two distinct
neighbors have pair correlation strictly less than
\begin{equation}\label{eq:neighbor}
 -16\varepsilon+\gamma+\frac{8(1+16\varepsilon-\gamma)}{n}
 \ \le\ \frac{5\beta^2}{16},
\end{equation}
since the corresponding path is absent and
\(1+16\varepsilon-\gamma\le5/4\).
For a vertex of degree \(d\ge1\), project the sum of its neighbors
onto the unit vector given by the vertex. The squared norm of
the sum is at least \(d^2\beta^2\). Expanding the square using
\eqref{eq:neighbor} bounds it above by
\(d+d(d-1)5\beta^2/16\), so \(d\le16/(11\beta^2)\).
Greedily choosing a vertex and removing its neighbors leaves an
independent set of size at least the survivor count divided by
\(1+16/(11\beta^2)\le7(1+\ln(1/\varepsilon))\).
For distinct words in this independent set,
\[
 g(x,y)<\beta+\frac{8(1-\beta)}n\le\beta+\beta^2/4.
\]
Since \(\beta<1/4\) and \(\varepsilon\le1/64\), this gives
\(d_H(x,y)>47n/128>(1/4+2\varepsilon)(n-8)\).
Choosing absolute \(A,B\) to cover the deletion budget and the
short-length bound proves \eqref{eq:retention}--\eqref{eq:expurgated-pairs}.

\section{Codes of fixed density in an affine space}\label{sec:affine}

Identify \(v\in\F^n\) with \(((-1)^{v_j})_{j=1}^n\), and
write \(g(v)=n^{-1}\sum_j(-1)^{v_j}\). In this notation the
correlation between two words is \(g(v+w)\).

\begin{theorem}\label{thm:affine}
Let \(n\ge1\), \(0<\varepsilon\le1/64\), \(0<\rho\le1\),
and \(q\ge0\) be an integer. Suppose \(V\le\F^n\), \(a\in\F^n\)
and \(C\subseteq a+V\) has \(|C|\ge\rho|V|\) and satisfies
the ball condition for \(L=5\). Let \(D\ge4\) be the least
integer with \(2^D>15\rho^{-16}\) and put \(s=2^D-1\).
If the set \(\{g(v):v\in V,\ g(v)<-\varepsilon\}\) has
at most \(q\) elements, then
\begin{equation}\label{eq:affine-bound}
 |C|\le |V|\le512s(2/\varepsilon)^{2(q+5)s}.
\end{equation}
For \(n\ge5/\varepsilon\), the bound improves to
\(2s(2/\varepsilon)^{2qs}\).

Alternatively, suppose \(a_0\in(0,1]\), \(b\ge0\),
\(a_0>(s-1)b\), and \(g(v)\le b\) on \(V\setminus\{0\}\).
If at most \(q\) distinct values lie in \((-a_0,-\varepsilon)\),
the two bounds on \(|V|\) hold with the respective additional
factors \(2^{sR_{q+5}}\) and \(2^{sR_q}\), where
\begin{equation}\label{eq:affine-R}
 R_t=\ceil{\frac{\ln 2+2ts\ln(2/\varepsilon)}
                         {a_0-(s-1)b}} .
\end{equation}
\end{theorem}

The first bound is polynomial for fixed \(\rho,q\), including for
linear codes with a bounded number of distinct weights above
\((1+\varepsilon)n/2\). This condition can allow positive
correlations larger than those in \eqref{eq:cubic}. For example,
using all nonzero linear forms of \(\F^d\) once and appending
\(2^d-1\) zero coordinates yields correlation
\(1/2-1/(2(2^d-1))\) on every nonzero direction.
The affine bound limits the size of any ball-condition subcode
of fixed density in such a space. For the alternative bound, at
fixed \(\rho,a_0,q\) the factor is polynomial whenever
\(a_0-(s-1)b\) stays bounded below by a positive constant.
In particular this holds for all sufficiently small \(\varepsilon\)
if \(b=\beta+\beta^2/4\) with \(\beta\) as in
Theorem~\ref{thm:expurgation}.

\subsection{From a four-dimensional affine space to a quintuple}
\label{sec:circuit}

Let \(W\) be a four-dimensional binary subspace and suppose
\(g(w)\ge-\delta\) on its nonzero directions, with
\(0\le\delta\le1/64\). In \(W\) choose a five-element
circuit \(b_1,\ldots,b_5\) minimizing \(T=\sum_i g(b_i)\).
Here a circuit has sum zero and every four of its vectors are
independent. A basis and its sum supply one such circuit.
Fix an index \(i\) and order the other four as \((\ell,j,k,m)\).
The five vectors
\[
 b_\ell,\quad b_\ell+b_j,\quad b_j+b_k,\quad b_k+b_m,\quad b_m
\]
give another circuit. Its first four form a basis by consecutive
sums starting at the left endpoint, and its fifth is their sum.
By minimality, canceling the endpoints yields
\[
 g(b_i)+g(b_j)+g(b_k)
 \le g(b_\ell+b_j)+g(b_j+b_k)+g(b_k+b_m).
\]
Each index is internal in 12 of the 24 orderings, and each
unordered pair is adjacent in 12. Hence, with
\(A_i=\sum_{u<v,\ u,v\ne i}g(b_u+b_v)\),
\begin{equation}\label{eq:exchange}
 A_i\ge T+g(b_i).
\end{equation}
For the five words \(a+b_i\) of any coset \(a+W\), we have
\(q_i=g(b_i)\), since the four other words sum to \(b_i\).
Writing \(P_i=\sum_{j\ne i}g(b_i+b_j)\), we obtain
\[
 h_i=A_i-g(b_i)\ge T\ge-5\delta,\qquad
 H-2h_i=3P_i+A_i-T+2g(b_i)\ge-15\delta.
\]
Indeed \eqref{eq:exchange} bounds the second expression below by
\(3P_i+3g(b_i)\). Each pair correlation is at least \(-\delta\).
By Lemma~\ref{lem:dual}, the fractional radius is at most
\(\tau+5\delta/16\), since the pair costs are at most
\((1+\delta)/4\le\tau\).

\subsection{Selecting directions in a dense affine space}\label{sec:directions}

Work in a direction space \(U\le\F^m\) for some length \(m\).
Let \(p(z)\) be a polynomial with nonnegative coefficients,
constant term \(\kappa>0\), and \(0\le p(z)\le1\) for \(|z|\le1\).
Sample independent uniform \(v_1,\ldots,v_D\) in \(U\), and
write \(v_I=\sum_{i\in I}v_i\) for nonempty \(I\subseteq[D]\).
Then
\begin{equation}\label{eq:charproduct}
 \E\prod_{\varnothing\ne I\subseteq[D]}p(g(v_I))\ge\kappa^s .
\end{equation}
To see this, expand the powers of \(g(v_I)\) using the
coordinate characters \(\chi_j(v)=(-1)^{v_j}\).
The identity \(\chi_j(v_I)=\prod_{i\in I}\chi_j(v_i)\)
makes every term a nonnegative coefficient times a product of
one character in each independent \(v_i\).
A nontrivial character has mean zero by translation by a point
where it equals \(-1\), and a trivial character has mean one.
All contributions therefore have nonnegative expectation. Taking
the constant term in each factor contributes \(\kappa^s\).

Each \(v_I\) is uniform in \(U\), by conditioning on all but
one summand. Thus the contribution to \eqref{eq:charproduct} from
dependent tuples is at most \(s/|U|\). Any positive contribution
from independent tuples with every \(g(v_I)\ge-\varepsilon\)
provides a \(D\)-dimensional subspace \(W\) in which all nonzero
directions have that lower bound.

Suppose \(S\subseteq a+U\) has density at least \(\rho\).
If \(W\) has been found, some coset of \(W\) in \(a+U\) has
density at least \(\rho\) in \(S\). By translation, write
\(f:W\to\{0,1\}\) for the indicator of \(S\) in that coset.
For uniform independent \(x,h_1,\ldots,h_j\) in \(W\), put
\[
 \Lambda_j=\E\prod_{I\subseteq[j]}
                f\left(x+\sum_{i\in I}h_i\right),
 \qquad \Lambda_0=\E f.
\]
For fixed \(h_1,\ldots,h_{j-1}\), the product factors into
two copies of the preceding product at \(x\) and \(x+h_j\),
which are independent uniform points. Averaging the square of
the resulting inner mean gives \(\Lambda_j\ge\Lambda_{j-1}^2\).
In particular, \(\Lambda_4\ge\rho^{16}\).
The probability that the four directions are dependent is
at most \(15/|W|<\rho^{16}\) by the choice of \(D\).
Thus \(S\) contains a full four-dimensional affine space
whose directions lie in \(W\), and Section~\ref{sec:circuit}
gives a quintuple of fractional radius at most \(\tau+5\varepsilon/16\).

\subsection{Controlling negative values and rounding}\label{sec:negative}

List the \(t\) distinct values below \(-\varepsilon\) in \(U\)
as \(-a_1,\ldots,-a_t\), and take the polynomial
\begin{equation}\label{eq:roots}
 p_0(z)=\prod_{\ell=1}^t
               \left(\frac{z+a_\ell}{1+a_\ell}\right)^2 .
\end{equation}
The empty product is one. Each factor lies in \([0,1]\) for
\(|z|\le1\), has nonnegative coefficients, and has constant term
at least \((\varepsilon/2)^2\).
For \(p=p_0\), any tuple containing a value below \(-\varepsilon\)
has product zero. If \(|U|>2s(2/\varepsilon)^{2ts}\), the
contribution of dependent tuples is less than \(\kappa^s/2\),
and \eqref{eq:charproduct} gives the desired \(W\).

Under the alternative assumptions, use \eqref{eq:roots}
with roots only at the values in \((-a_0,-\varepsilon)\), and put
\(p(z)=((1+z)/2)^{R_t}p_0(z)\).
Then \(\kappa\ge2^{-R_t}(\varepsilon/2)^{2t}\).
An independent tuple containing a bad value has product zero
if any factor is a root. In the other case at least one
correlation is at most \(-a_0\), and all other correlations
are at most \(b\). Its product divided by \(\kappa^s\)
is bounded above by
\begin{align}
 [(1-a_0)(1+b)^{s-1}]^{R_t}(2/\varepsilon)^{2ts}
 &\le e^{-[a_0-(s-1)b]R_t}(2/\varepsilon)^{2ts}
 \le \tfrac12. \label{eq:affine-gap}
\end{align}
The inequalities use \(1+x\le e^x\) and \eqref{eq:affine-R}.
Consequently the contribution of those independent tuples is at
most \(\kappa^s/2\). If \(|U|>2s\,2^{sR_t}(2/\varepsilon)^{2ts}\),
dependent tuples contribute strictly less than \(\kappa^s/2\).
Again \eqref{eq:charproduct} supplies \(W\).
In both arguments an upper bound of \(t\) on the number of
roots can be used in the size thresholds, since those thresholds
are nondecreasing in \(t\).

For \(n\ge5/\varepsilon\), apply the respective argument to
\(U=V\). It gives a quintuple if the applicable size bound is
exceeded. By Lemma~\ref{lem:dual}, its five integral distances
are at most \((\tau+5\varepsilon/16)n+5/2\le(\tau+\varepsilon)n\),
since \(5/2\le\varepsilon n/2\).
This contradicts the ball condition and proves the large-length
bounds.

For the general bounds, \(|V|\le256\) suffices if \(n\le8\).
Otherwise partition \(a+V\) by its first eight bits. One
fiber has density at least \(\rho\), since the fibers have
equal sizes. The common direction space
\(V_0=\{v\in V:v_1=\cdots=v_8=0\}\) has index at most \(256\).
Shorten the fiber on the eight fixed bits. Shortening is injective,
and the direction \(v\in V_0\) has new correlation
\begin{equation}\label{eq:affine-shortening}
 g'(v)=\frac{ng(v)-8}{n-8},\qquad
 g'(v)<-\varepsilon\ \Longleftrightarrow\
 g(v)<-\varepsilon+\frac{8(1+\varepsilon)}n.
\end{equation}
The half-open interval of original values that cross below
\(-\varepsilon\) has length at most \(65/(8n)<10/n\).
The original values are on the grid \(1-2j/n\) for
\(0\le j\le n\), so at most five distinct values cross.
Also \(g'(v)\le g(v)\), which preserves the upper bound \(b\)
and keeps every value at or below \(-a_0\) there.
Thus the shortened direction space has at most \(q+5\) relevant
values in each case. If \(|V|\) exceeds the claimed general bound,
the respective argument finds a quintuple after shortening.
A rounded center extends on the eight fixed bits, yielding
distances at most
\((\tau+5\varepsilon/16)(n-8)+5/2\le(\tau+\varepsilon)n\)
by \(8\tau=5/2\). The contradiction proves
Theorem~\ref{thm:affine}.

\section{Bounds using projected correlations}\label{sec:projection}

\begin{theorem}\label{thm:projected}
Let \(n\ge1\), \(0<\varepsilon\le1/64\), and let \(C\) satisfy
the ball condition for \(L=5\). For a nonnegative integer \(r\)
define
\begin{align*}
 c&=\frac{\tau}{64B_5},
 &D_p&=1+\frac{2}{\sqrt c},
 &J&=\ceil{\log_2(1/\sqrt\varepsilon)},\\
 N_r&=(1+J)\ceil{D_p^r},
 &M&=\max\{40,\ceil{(4B_5/\varepsilon)^3}\}.
\end{align*}
If an orthogonal projection \(P\) of rank at most \(r\), with
\(Q=I-P\), satisfies
\begin{equation}\label{eq:projected}
 \ip{Qx}{Qy}\le c\bigl(\varepsilon+
              \min\{\|Px\|^2,\|Py\|^2\}\bigr)
 \qquad(x,y\in C,\ x\ne y),
\end{equation}
then \(|C|<N_r M\).
If \(C\) has a partition into blocks, each with its own
rank-at-most-\(r\) projection satisfying \eqref{eq:projected}
within the block, and \(g(x,y)\le c\varepsilon\) across blocks,
then \(|C|<N_r M^2\).
For each fixed \(K\ge0\), both bounds are polynomial in
\(1/\varepsilon\) when \(r\le K\ln(1/\varepsilon)\).
\end{theorem}

The projection can capture a shared component that accounts
for large positive pair correlations. For example, if \(k\)
coordinates are fixed throughout a code, take \(P\) onto the
span of the vector equal to the common pattern there and zero
elsewhere. Then \(\|Px\|^2=k/n\) for every word, and the bound
in \eqref{eq:projected} concerns only the contributions from
the remaining coordinates. If those contributions are nonpositive
on distinct pairs, the rank-one bound applies, even when the full
correlations exceed the ceiling in \eqref{eq:cubic}.

\begin{proof}
We use the following covering bound in the range of \(P\).
A ball of radius \(R\) in dimension \(d\) is covered by at
most \((1+2/\lambda)^d\) balls of radius \(\lambda R\).
A maximal \(\lambda R\)-separated set of centers covers the
ball, and the open balls of radius \(\lambda R/2\) about these
centers are disjoint inside a ball of radius \(R+\lambda R/2\).
The volume ratio gives the bound and guarantees that a greedy
selection terminates. In dimension zero a singleton suffices.

Let \(R_j=2^j\sqrt{\varepsilon}\) for \(0\le j\le J\) and partition
the projected words into the ball \(\|Px\|\le R_0\) and the shells
\(R_j/2<\|Px\|\le R_j\) for \(1\le j\le J\).
These cover the code because \(R_J\ge1\). In shell \(j\) cover
the radius-\(R_j\) ball by balls of radius \(\sqrt cR_j\).
Assign each word to one covering ball, giving at most \(N_r\)
cells in total.

Let \(S\) be a nonempty cell in shell \(j\), with covering
center \(v\), and write \(\mu_S=\mu(S)\) and
\(u_S=\varepsilon+\tau\|\mu_S\|^2\).
Averaging gives \(\|P\mu_S-v\|\le\sqrt cR_j\).
In an outer shell,
\(\|P\mu_S\|\ge\|Px\|-2\sqrt cR_j\ge R_j/4\),
since \(\sqrt c\le1/8\).
In the inner ball, \(u_S\ge\varepsilon=R_0^2\).
Thus \(\varepsilon+R_j^2\le (16/\tau)u_S\) in every cell.

Let \(\sigma_S,\sigma_P,\sigma_Q\) be the Frobenius norms of
the covariance operators of \(X,PX,QX\), respectively, for a
uniform \(X\) in \(S\).
The Frobenius norm of a positive semidefinite operator is at most
its trace. Hence the least-squares property of the mean gives
\begin{equation}\label{eq:projection-cov}
 \sigma_P\le\E\|P(X-\mu_S)\|^2
 \le\E\|PX-v\|^2\le cR_j^2\le u_S/(4B_5).
\end{equation}
For an independent copy \(Y\), the Frobenius norm of the
covariance of \(EX\), for \(E=I,P,Q\), is the \(L^2\) norm of
\(\ip{E(X-\mu_S)}{E(Y-\mu_S)}\), by the centered form of the
second moment identity used in \eqref{eq:moment}.
Orthogonality and the triangle inequality in \(L^2\) imply
\(\sigma_S\le\sigma_P+\sigma_Q\).

If \(|C|\ge N_r M\), some cell \(S\) has at least \(M\) words.
For distinct words in it, \eqref{eq:projected} bounds the positive
part of the residual correlation by
\(c(\varepsilon+R_j^2)\le u_S/(4B_5)\).
Each diagonal correlation is at most one, and
\(1/|S|\le(u_S/(4B_5))^3\) by the definition of \(M\).
Taking \(Z=QX\) in \eqref{eq:moment} gives
\begin{equation}\label{eq:projection-tail}
 \sigma_Q^3\le 2\bigl((u_S/(4B_5))^3+1/|S|\bigr)
       \le 4(u_S/(4B_5))^3.
\end{equation}
Now \(\sigma_S<u_S/B_5\) by \eqref{eq:projection-cov}
and \eqref{eq:projection-tail}.
Since \(|S|\ge40\), Lemma~\ref{lem:cov} gives a forbidden
quintuple. This proves \(|C|<N_r M\).

For the block assertion, each block has size less than \(N_r M\).
Take one representative from each nonempty block. The representative
code has the same ball condition and satisfies \eqref{eq:projected}
for \(P=0\). Its projected words lie in a single cell, and the same
argument bounds their number by less than \(M\). This gives the
claimed product bound, also valid for the empty code.
Finally, \(\ceil{D_p^r}\le2\varepsilon^{-K\ln D_p}\) for
\(r\le K\ln(1/\varepsilon)\), and
\(1+J=O(1+\ln(1/\varepsilon))\), \(M=O(\varepsilon^{-3})\).
\end{proof}

\begin{corollary}\label{cor:covariance}
Under the ball condition for \(L=5\), let \(C\ne\varnothing\)
and \(0<\varepsilon\le1/64\).
Let \(\lambda_1\ge\cdots\ge\lambda_n\ge0\) be the eigenvalues of
the covariance operator of a uniform word \(X\) in \(C\).
If \(\sum_{i>r}\lambda_i\le1/32\) for some integer \(r\ge0\),
then \(|C|\le8\cdot9^r\).
In particular, for fixed \(L_0>0\), decay
\(\lambda_i\le L_0D_p^{-i}\) for all \(i\) gives a bound
independent of \(\varepsilon\) and \(n\).
\end{corollary}

\begin{proof}
Let \(P\) project onto the first \(\min(r,n)\) eigenvectors
and let \(Q=I-P\).
Writing \(\mu=\E X\), the tail assumption gives
\(\E\|Q(X-\mu)\|^2\le1/32\).
By Markov's inequality at least half the words have
\(\|Q(x-\mu)\|\le1/4\).
Cover the projected unit ball by \(9^r\) balls of radius \(1/4\)
using the covering bound above. Within one covering ball, any
two retained words have projected and complementary distances at
most \(1/2\) each. Thus their squared distance is at most \(1/2\)
and their Hamming distance at most \(n/8\).
A ball centered on one of these words therefore contains the
whole cell, so the ball condition permits at most four retained
words in each cell. This bounds \(|C|\) by \(8\cdot9^r\).
Under the decay assumption, take any fixed \(r\) with
\(L_0D_p^{-r}/(D_p-1)\le1/32\), which bounds the trace tail by
summing a geometric series.
\end{proof}

\section{The five-word polynomial question}\label{sec:question}

Theorem~\ref{thm:expurgation} reduces the unrestricted five-word
polynomial size question to codes satisfying the same ball
condition and the additional ceiling \(g(x,y)\le\beta+\beta^2/4\)
for all distinct pairs. Indeed a polynomial bound on the retained
code, multiplied by the logarithmic denominator in
\eqref{eq:retention} and with the deletion budget added, would
give a polynomial bound on the original code.
This ceiling is of order \(1/\sqrt{\ln(1/\varepsilon)}\), whereas
the sufficient ceiling in \eqref{eq:cubic} is linear in
\(\varepsilon\). The question in this reduced correlation range
remains open.

The bias-dependent bound also gives a direct reduction with
polynomial loss. Join pairs of words whose correlation is at least
\(\beta\). Every nonempty neighborhood has mean with inner product
at least \(\beta\) with the apex, so its squared norm is at least
\(\beta^2\). Applying \eqref{eq:main} to that neighborhood
bounds its size by \(\exp(O(\beta^{-2}))\).
A greedy independent set therefore loses at most a polynomial
factor and has \(g(x,y)<\beta\) for distinct words.
Theorem~\ref{thm:expurgation} gives the stronger retention
bound \eqref{eq:retention} after its deletion budget.

\section*{Data and code availability}
This preprint presents a theoretical mathematical proof; no external empirical datasets were generated or analyzed.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}
\endgroup
\end{document}